\documentclass[11pt]{amsart}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi

\usepackage{amssymb, mathtools}
\usepackage{microtype}
\usepackage[letterpaper, margin=1.15in, heightrounded]{geometry}
\usepackage{xcolor}
\definecolor{linkred}{rgb}{0.7,0.2,0.2}

\usepackage{hyperref}
\usepackage{bookmark}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=linkred,
  urlcolor=blue,
  bookmarksnumbered=true,
  bookmarksopen=true,
  pdftitle={Gieseker\textendash{}Petri and Green on a nodal projective line},
  pdfauthor={Maksym Fedorchuk},
  pdfsubject={Gieseker\textendash{}Petri multiplication and Green's canonical syzygies}
}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{claim}[theorem]{Claim}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\XX}{\mathcal{X}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\longhookrightarrow}{\lhook\joinrel\longrightarrow}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\charac}{char}

\allowdisplaybreaks[1]

\title{Gieseker--Petri and Green on a nodal projective line}

\author{Maksym Fedorchuk}
\address{Department of Mathematics, Boston College, 140 Commonwealth Ave, Chestnut Hill, MA 02467, USA}
\email{maksym.fedorchuk@bc.edu}

\date{December 4, 2026}

\begin{document}

\begin{abstract}
In each genus $g \ge 3$, we exhibit a single rational $g$-nodal curve over $\QQ$ on which both Petri injectivity and the critical Green vanishing can be seen explicitly. For Petri, the key is a degree obstruction for a polynomial in two variables, which works in arbitrary characteristic. For Green, Park's comparison reduces the characteristic-zero vanishing to a leading-coefficient calculation. This gives yet another variation on the existing proofs of the classical Gieseker--Petri theorem and Green's conjecture for generic curves.
\end{abstract}

\maketitle

\section{Introduction}

In this note we report on AI-discovered short proofs of two classical results on canonical differentials of a general curve: the Gieseker--Petri theorem in arbitrary characteristic and the critical vanishing in Green's conjecture in characteristic zero.

\subsection*{Degeneration: \texorpdfstring{$g$}{g}-nodal irreducible rational curve}
Fix a scalar $\rho \neq 0, 1$ and points $b_1, \ldots, b_g$ on the affine line with coordinate $z$, set $a_i \coloneqq \rho b_i$, and assume that the $2g$ points $a_1, \ldots, a_g, b_1, \ldots, b_g$ are nonzero and pairwise distinct. Let $X$ be the integral curve obtained from $\PP^1$ by identifying $a_i$ with $b_i$ for each $i = 1, \ldots, g$. Then $X$ is a rational curve with $g$ ordinary nodes and arithmetic genus $g$. By a \emph{partial normalization} of $X$, we mean a curve obtained by retaining any subset of these $g$ identifications.

Both arguments exploit the same elementary feature of the dilation $f(z) \mapsto f(\rho z)$, namely that it acts diagonally on the monomials $z^j$ with distinct eigenvalues $\rho^j$ up to the multiplicative order of $\rho$.

Our first main result recovers the Gieseker--Petri theorem:

\begin{theorem}[Gieseker--Petri]\label{thm:gp}
Over any algebraically closed field, a general smooth projective curve $C$ of genus $g$ has injective Petri multiplication
\[
  H^0(C, L) \otimes H^0(C, \omega_C \otimes L^{-1}) \longrightarrow H^0(C, \omega_C)
\]
for every line bundle $L$ on $C$.
\end{theorem}

Our second result concerns the Koszul cohomology groups $K_{q,1}(X, \omega_X)$ introduced by Green \cite{Gre84} (see \eqref{eq:koszul} below):

\begin{theorem}[Generic Green vanishing]\label{thm:green}
Let $g \ge 3$, $q \coloneqq \lfloor g/2 \rfloor$, and $d \coloneqq \lceil g/2 \rceil$. Over an algebraically closed field of characteristic zero, if $\ord(\rho) > d$, then
\[
  K_{q,1}(X, \omega_X) = 0
\]
for every choice of distinct nonzero pairs $b_i, \rho b_i$ as above. Consequently, the same critical vanishing holds on a general smooth curve of genus $g$.
\end{theorem}

While our proof of Theorem~\ref{thm:gp} requires separated valuations on the points $b_i$, Theorem~\ref{thm:green} places no such restriction on them. The two results therefore apply simultaneously to an explicit curve over $\QQ$: for any $g \ge 2$, choose a prime $\ell$ such that $2$ has multiplicative order greater than $2g-2$ modulo $\ell$ (for example, any prime $\ell > 2^{2g-2}$), and glue
\begin{equation}\label{eq:common}
  \ell^i \sim 2\ell^i, \qquad 1 \le i \le g,
\end{equation}
on $\PP^1_\QQ$. In Proposition~\ref{prop:rational}, we show that the $\ell$-adic valuation argument implies the Gieseker--Petri property for every complex line bundle on this curve and on all of its partial normalizations; for $g \ge 3$, Theorem~\ref{thm:green} yields the critical Green vanishing on the very same curve.

\subsection*{Relation to earlier proofs}
Theorem~\ref{thm:gp}, strengthening the Brill--Noether theorem of Griffiths and Harris \cite{GH80}, is classical, with proofs due to Gieseker \cite{Gie82}, Eisenbud--Harris \cite{EH83} (see also Welters \cite{Wel85} for characteristic-free degeneration arguments), and Lazarsfeld \cite{Laz86}. More recent degeneration proofs include the limit linear series framework of Osserman \cite{Oss06} and the elliptic-chain approach of Chan--Osserman--Pflueger \cite{COP19}. Like Gieseker's proof, our argument degenerates to a rational nodal curve without invoking limit linear series, though here the central fiber is irreducible. Instead, the mechanism is reminiscent of the vanishing-order argument of Castorena and Teixidor i Bigas \cite[Claim~2.7]{CT08}, who obtain a gain of two on successive elliptic components; here the analogous gain takes place across successive valuation scales of a single two-variable polynomial on the normalization. Tropical and non-Archimedean specialization proofs via chains of loops were developed by Baker \cite{Bak08}, Cools--Draisma--Payne--Robeva \cite{CDPR12}, and Jensen--Payne \cite{JP14}.

For Theorem~\ref{thm:green}, the generic vanishing in Green's conjecture \cite{Gre84} was first proved by Voisin \cite{Voi02, Voi05} using curves on K3 surfaces (later extended to all smooth curves on arbitrary K3 surfaces by Aprodu and Farkas \cite{AF11}, and given a shorter proof via universal secant bundles by Kemeny \cite{Kem21}). A different approach via tangent-developable surfaces and cuspidal hyperplane sections was introduced by Aprodu--Farkas--Papadima--Raicu--Weyman \cite{AFPRW19}, while Raicu and Sam \cite{RS22} established generic Green's conjecture in characteristic zero and in large positive characteristic via bi-graded Koszul modules and K3 carpets. Building on the study of singularities and syzygies of secant varieties of curves by Ein--Niu--Park \cite{ENP20}, Park \cite{Par25} recast the tangent-developable argument in terms of secant varieties, recovering it for the diagonal conic in $\Sym^2 \PP^1$. Replacing the diagonal conic with the conic parametrizing pairs $\{z, \rho z\}$ replaces cusps by ordinary nodes and differentiation by the multiplicative divided difference \eqref{eq:R}.

\subsection*{Disclosure of AI assistance}
The choice of nodal curve in this paper grew out of a different problem. I had asked OpenAI's Astra~6.2 to study the Gieseker--Petri map for a rational curve with a single $A_{2g}$-cusp, beginning with the explicit crimp $u = v + v^2$. While that investigation was under way (and the Gieseker--Petri property was established for generic $A_{2g}$-cuspidal curves up to $g \le 25$), I asked whether splitting the cusp into $g$ ordinary nodes would make the Petri map easier to study on the normalization. This led, in the course of my exchange with Astra, to the particular irreducible curve used here: on one copy of $\PP^1$, identify
\[
  s^{m_i} \sim \rho s^{m_i}, \qquad 0 < m_1 < \cdots < m_g,
\]
with the same multiplier $\rho$ at every node. The distinct valuations allow the gluing conditions to be examined one node at a time. Once I recognized this, the nodal curve became the starting point of the proof; no result about the original cusp was needed.

Rational nodal degenerations already occur in Gieseker's work. What the exchange helped find was this particular configuration of branch pairs and the polynomial argument it admits. The same curve subsequently provided the example used in the proof of the critical Green vanishing.

I warmly thank Keerthi Madapusi for making the ChatGPT workspace available to me. Google's Gemini was used to revise and polish the ChatGPT-generated exposition.

\section{The Petri map on the nodal curve}\label{sec:petri}

Let $K$ be an algebraically closed valued field with additive valuation $v$ and residue field $k$. Assume that $g \ge 2$, that $\rho \in K^\times$ is a unit whose residue $r \in k^\times$ has multiplicative order strictly greater than $2g-2$ (infinite order is allowed), and that
\[
  0 < v(b_1) < \cdots < v(b_g).
\]
Notice that over any algebraically closed ground field $k$ of arbitrary characteristic, we may realize these hypotheses by passing to $K = \overline{k((s))}$, taking $b_i = s^{m_i}$ with $0 < m_1 < \cdots < m_g$, and choosing $\rho \in k^\times$ to be a root of unity of order greater than $2g-2$ and prime to $\charac k$.

\begin{proposition}\label{prop:partial}
Under the hypotheses above, every partial normalization $Y$ of $X$ satisfies the Gieseker--Petri property: the Petri map is injective for every line bundle $A$ on $Y$.
\end{proposition}

\begin{proof}
Let $Y$ be the partial normalization retaining $h$ of the $g$ nodes, reindexed so that $0 < v(b_1) < \cdots < v(b_h)$. If $h = 0$, then $Y \simeq \PP^1$ and at least one of $H^0(Y, A)$ and $H^0(Y, \omega_Y \otimes A^{-1})$ vanishes. Assume henceforth that $h \ge 1$, and set $n \coloneqq \deg A$. We may assume $0 \le n \le 2h-2$, as otherwise one of the two spaces of sections is zero.

Write $D(x) \coloneqq \prod_{i=1}^h (x - a_i)(x - b_i)$. Choose a trivialization of the pullback $\nu^* A \simeq \OO_{\PP^1}(n)$ over the affine line $\PP^1 \setminus \{\infty\}$. Then $A$ is specified by nonzero gluing scalars $\lambda_1, \ldots, \lambda_h \in K^\times$, and its global sections are identified with polynomials $f(x) \in K[x]$ of degree at most $n$ satisfying $f(a_i) = \lambda_i f(b_i)$ for $1 \le i \le h$.

In the dual frame, a global section of $\nu^*(\omega_Y \otimes A^{-1})$ takes the form $w(x)\,dx/D(x)$ for a polynomial $w(x) \in K[x]$ of degree at most $2h - 2 - n$, since sections of $\nu^*\omega_Y$ are differentials with at most simple poles at the $2h$ branch points. A differential on $\PP^1$ descends to $\omega_Y$ if and only if its residues at $a_i$ and $b_i$ sum to zero for each $i$. Twisting by the local frame of $A$, we see that $w(x)\,dx/D(x)$ descends to $H^0(Y, \omega_Y \otimes A^{-1})$ if and only if
\begin{equation}\label{eq:res}
  w(a_i) = \mu_i w(b_i), \qquad \lambda_i \mu_i = -\frac{D'(a_i)}{D'(b_i)}, \qquad 1 \le i \le h.
\end{equation}

Suppose for contradiction that there is a nonzero tensor $\sum_j f_j \otimes w_j$ in the kernel of the Petri map for $A$. Separating the two factors into distinct variables defines a nonzero polynomial $T(x, y) \coloneqq \sum_j f_j(x) w_j(y) \in K[x, y]$, because the tensor product of the two spaces of polynomials embeds into $K[x, y]$. Since multiplication corresponds to restriction to the diagonal, $T$ satisfies
\begin{gather}
  T(x, x) = 0, \qquad \deg T \le 2h - 2, \label{eq:budget} \\
  T(a_i, y) = \lambda_i T(b_i, y), \qquad T(x, a_i) = \mu_i T(x, b_i) \quad (1 \le i \le h), \label{eq:glue}
\end{gather}
where $\deg T$ denotes total degree.

For each $i = 1, \ldots, h$, form $T(b_i X, b_i Y)$, divide by a coefficient of minimal valuation, and reduce modulo the maximal ideal of the valuation ring of $K$. Let $P_i(X, Y) \in k[X, Y]$ be the resulting nonzero polynomial. Clearly $P_i(X, X) = 0$. A monomial $x^a y^b$ with nonzero coefficient $[x^a y^b]T$ survives in $P_i$ if and only if it minimizes the quantity
\[
  v([x^a y^b]T) + (a + b) v(b_i).
\]
Let $l_i$ and $u_i$ denote the least and greatest total degrees of monomials appearing in $P_i$. If a monomial of total degree $N_1$ minimizes the expression at $i$ and a monomial of total degree $N_2$ minimizes it at $i+1$, adding the two minimality inequalities gives $(v(b_{i+1}) - v(b_i))(N_1 - N_2) \ge 0$, whence $N_1 \ge N_2$. In particular,
\begin{equation}\label{eq:order}
  u_1 \le 2h - 2, \qquad l_i \ge u_{i+1} \quad (1 \le i < h).
\end{equation}

Set $M_i \coloneqq 2(h - i)$. In the ratio $-D'(a_i)/D'(b_i)$ from \eqref{eq:res}, the factor $(a_i - b_i)/(b_i - a_i) = -1$ cancels the minus sign, leaving
\[
  \lambda_i \mu_i = \prod_{j \neq i} \frac{(a_i - a_j)(a_i - b_j)}{(b_i - a_j)(b_i - b_j)}.
\]
For $j < i$, we have $v(a_j) = v(b_j) < v(a_i) = v(b_i)$, so the terms $a_j, b_j$ dominate and the $j$th factor has residue $1$. For $j > i$, we have $v(a_j) = v(b_j) > v(a_i) = v(b_i)$, so $a_i, b_i$ dominate and the $j$th factor has residue $r^2$. Therefore,
\begin{equation}\label{eq:resval}
  v(\lambda_i \mu_i) = 0, \qquad \overline{\lambda_i \mu_i} = r^{M_i}.
\end{equation}

\begin{claim}\label{clm:two-degrees}
For every $i = 1, \ldots, h$, the polynomial $P_i$ cannot be supported entirely in total degrees $M_i$ and $M_i + 1$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:two-degrees}]
\renewcommand{\qedsymbol}{$\lozenge$}%
Write $P \coloneqq P_i$ and $M \coloneqq M_i$, and suppose to the contrary that every monomial of $P$ has total degree $M$ or $M+1$.

Suppose first that $\lambda_i$ and $\mu_i$ are units, with residues $\alpha, \beta \in k^\times$. By \eqref{eq:resval}, $\alpha \beta = r^M$. Reducing \eqref{eq:glue} at scale $b_i$ gives
\[
  P(r, Y) = \alpha P(1, Y) \qquad \text{and} \qquad P(X, r) = \beta P(X, 1).
\]
Write
\[
  P(X, Y) = \sum_{j=0}^{M} f_j X^j Y^{M-j} + \sum_{j=0}^{M+1} g_j X^j Y^{M+1-j},
\]
and extend the sequences $(f_j)$ and $(g_j)$ by zero outside the displayed ranges. Set $c_j \coloneqq r^j - \alpha$ for all $j \in \ZZ$. Equating the coefficients of $Y^{M+1-j}$ in $P(r, Y) = \alpha P(1, Y)$ yields $c_j g_j = -c_{j-1} f_{j-1}$. Equating the coefficients of $X^j$ in $P(X, r) = \beta P(X, 1)$ gives
\[
  (r^{M-j} - \beta) f_j + (r^{M+1-j} - \beta) g_j = 0.
\]
Multiplying by $r^j$ and substituting $r^M = \alpha \beta$, we can cancel $-\beta \neq 0$ to obtain
\begin{equation}\label{eq:rec}
  c_j g_j = -c_{j-1} f_{j-1}, \qquad c_j f_j = -r c_{j-1} g_j
\end{equation}
for all $j \in \ZZ$. Eliminating $g_j$ gives $c_j^2 f_j = r c_{j-1}^2 f_{j-1}$. Since $f_{-1} = 0$ and $k$ is a field, induction on $j$ yields $c_j f_j = 0$ for all $j$. Substituting back into \eqref{eq:rec}, we find that both $c_j$ and $c_{j-1}$ annihilate $g_j$ (as $r \neq 0$). Because $c_j - c_{j-1} = r^{j-1}(r - 1) \neq 0$, at least one of $c_j, c_{j-1}$ is nonzero, so $g_j = 0$ for every $j$. Moreover, since $\ord(r) > 2g - 2 \ge M$, the powers $1, r, \ldots, r^M$ are pairwise distinct, so at most one $c_j$ ($0 \le j \le M$) vanishes. Hence $P$ consists of a single nonzero monomial, which cannot vanish on the diagonal $X = Y$, a contradiction.

If instead $\lambda_i$ and $\mu_i$ are not units, then their valuations have opposite signs by \eqref{eq:resval}. If $v(\lambda_i) > 0$, reducing the first identity of \eqref{eq:glue} directly and the second after dividing by $\mu_i$ gives $P(r, Y) = 0$ and $P(X, 1) = 0$. If $v(\lambda_i) < 0$, the symmetric procedure yields $P(1, Y) = 0$ and $P(X, r) = 0$. In either case, $P(X, Y) = (X - c)(Y - c') Q(X, Y)$ for some $c, c' \in k^\times$ and nonzero $Q \in k[X, Y]$. Then the lowest-degree homogeneous part of $P$ is $cc'$ times that of $Q$, while the highest-degree homogeneous part of $P$ is $XY$ times that of $Q$, so the least and greatest total degrees in $P$ differ by at least $2$. This again contradicts our support hypothesis.
\end{proof}

We now finish the proof by downward induction on $i$. For $i = h$ we have $l_h \ge 0 = M_h$, so Claim~\ref{clm:two-degrees} forces $u_h \ge 2$. If $u_{i+1} \ge M_{i+1} + 2 = M_i$, then \eqref{eq:order} gives $l_i \ge M_i$, and Claim~\ref{clm:two-degrees} forces $u_i \ge M_i + 2$. Continuing to $i = 1$, we obtain $u_1 \ge M_1 + 2 = 2h$, contradicting \eqref{eq:budget}.
\end{proof}

\section{Specialization and the rational example}\label{sec:smooth}

The reason Proposition~\ref{prop:partial} must cover every partial normalization of $X$ is that, in a one-parameter smoothing, a line bundle on the generic fiber may specialize to a line bundle of degree $1$ on a rational bridge over a node, which decouples the two branches of that node on the level of global sections. We record this specialization step explicitly, since spaces of sections need not commute with base change (cf.\ \cite{Bak08} for the general specialization formalism on regular semistable models).

\begin{lemma}\label{lem:spec}
Let $X$ be an integral rational curve with $g \ge 2$ ordinary nodes over an algebraically closed field $K$. If the Petri map is injective for every line bundle on every partial normalization of $X$, then $X$ admits a smoothing whose geometric generic fiber satisfies the Gieseker--Petri property.
\end{lemma}

\begin{proof}
Since $g \ge 2$, the curve $X$ is Deligne--Mumford stable. In a versal deformation of $X$, the $g$ nodes have independent smoothing parameters \cite[\S1]{DM69}; setting all of them equal to $t$ yields a projective smoothing over $R \coloneqq K[[t]]$ with regular total space and completed local equations $xy = t$ at the nodes.

Suppose that some line bundle on the geometric generic fiber admits a nonzero tensor in the kernel of its Petri map. Both the line bundle and the tensor are defined over a finite extension $L'$ of $\Frac(R)$. Since $R$ is excellent and Henselian, its integral closure $R'$ in $L'$ is again a complete discrete valuation ring with residue field $K$. Let $\pi$ be a uniformizer of $R'$ and let $e$ be the ramification index, so that after absorbing a unit the completed local equation at each node after base change to $R'$ takes the form $xy = \pi^e$.

Resolve these $A_{e-1}$-singularities minimally to obtain a regular semistable model $\widetilde{\XX} \to \Spec R'$ with special fiber $Z$. Taking the closure of a representing divisor extends the generic line bundle to an invertible sheaf $\LL$ on the regular surface $\widetilde{\XX}$. When $e = 1$, no blowups are needed, $Z = X$, and we set $Y \coloneqq X$ and $A \coloneqq \LL|_X$.

Assume now that $e \ge 2$. The strict transform $C_0$ of $X$ is its normalization $\PP^1$, and over each node a chain of $e - 1$ smooth rational curves connects the two branches $a_i$ and $b_i$. Twisting $\LL$ by components of a chain changes its multidegree on that chain by the image of the $(e-1) \times (e-1)$ tridiagonal intersection matrix with $-2$ on the diagonal and $1$ on the sub- and superdiagonals. This matrix has determinant $(-1)^{e-1} e$, and the map $(d_1, \ldots, d_{e-1}) \mapsto \sum_{j=1}^{e-1} j d_j \pmod{e}$ kills its columns and surjects onto $\ZZ/e\ZZ$, thereby identifying its cokernel. Because the chains over distinct nodes are disjoint, we may twist $\LL$ by vertical components so that on each chain its multidegree is either $(0, \ldots, 0)$ or a single $1$ with all other entries $0$.

Let $Y$ be the partial normalization of $X$ obtained by retaining the nodes whose chains have multidegree zero and normalizing the remaining nodes. On a chain of multidegree zero, a global section of $\LL|_Z$ is constant on every component and therefore transmits a single value from one end to the other; the resulting endpoint identifications descend $\LL|_{C_0}$ to a line bundle $A$ on $Y$. On a chain containing a component of degree $1$, any two independently prescribed endpoint values extend uniquely across the chain, since a section of $\OO_{\PP^1}(1)$ is uniquely determined by its values at two distinct points.

Next consider the residual bundle $\omega_Z \otimes \LL^{-1}|_Z$. The dualizing sheaf $\omega_Z$ is trivial on each exceptional component and restricts on $C_0$ to $\omega_{C_0}\bigl(\sum_{i=1}^g (a_i + b_i)\bigr)$. Along a chain of multidegree zero, an ordinary dualizing differential has opposite residues at the two external attachment points, because the residue changes sign across every node and between the two poles on each rational bridge component; for $\omega_Z \otimes \LL^{-1}|_Z$, this condition is twisted by the inverse of the gluing isomorphism for $A$. On a chain containing a component of degree $1$ for $\LL$, the residual bundle has degree $-1$ on that component, forcing any global section to vanish on that component and hence on both adjacent degree-zero subchains; vanishing at the outer attachment points kills the allowed simple poles there. Restriction to $C_0$ therefore induces compatible isomorphisms
\begin{equation}\label{eq:restrict}
  H^0(Z, \LL|_Z) \simeq H^0(Y, A), \qquad
  H^0(Z, \omega_Z \otimes \LL^{-1}|_Z) \simeq H^0(Y, \omega_Y \otimes A^{-1}),
\end{equation}
under which the multiplication maps agree. (For $e = 1$, \eqref{eq:restrict} holds tautologically.)

It remains to check that the generic Petri relation specializes to a nonzero relation on $Z$. For $\mathcal{F} = \LL$ and $\mathcal{F} = \omega_{\widetilde{\XX}/R'} \otimes \LL^{-1}$, the $R'$-module $M_{\mathcal{F}} \coloneqq H^0(\widetilde{\XX}, \mathcal{F})$ is finite and free, and forms a lattice in the generic space of sections. The short exact sequence for multiplication by $\pi$ gives injections
\[
  M_{\mathcal{F}} / \pi M_{\mathcal{F}} \longhookrightarrow H^0(Z, \mathcal{F}|_Z).
\]
Scale the generic Petri relation by a power of $\pi$ so that it lies in $M_{\LL} \otimes_{R'} M_{\omega_{\widetilde{\XX}/R'} \otimes \LL^{-1}}$ but not in $\pi$ times this tensor product. Its image under multiplication vanishes in $H^0(\widetilde{\XX}, \omega_{\widetilde{\XX}/R'})$ because it vanishes generically and the latter module is torsion-free. On the other hand, its reduction modulo $\pi$ is nonzero in $H^0(Z, \LL|_Z) \otimes_K H^0(Z, \omega_Z \otimes \LL^{-1}|_Z)$, since the tensor product over $K$ of two injections remains injective. Via \eqref{eq:restrict}, we obtain a nonzero element in the kernel of the Petri map for $A$ on $Y$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gp}]
The cases $g = 0$ and $g = 1$ are immediate from degrees and Serre duality. Assume $g \ge 2$. Over the given algebraically closed field $k$, pass to $K = \overline{k((s))}$ as in \S\ref{sec:petri}; Proposition~\ref{prop:partial} and Lemma~\ref{lem:spec} then produce a smooth geometric curve of genus $g$ over an extension of $k$ satisfying the Gieseker--Petri property.

To deduce that this property holds on a dense open substack of $\MM_g$, choose a smooth atlas $U \to \MM_g$. Working \'etale locally on $U$, pick a section of the universal curve $\mathcal{C} \to U$ so that for each $0 \le n \le 2g-2$ the relative Picard scheme $\Pic^n(\mathcal{C}/U) \to U$ is proper and carries a Poincar\'e bundle $\mathcal{P}$. On each reduced locally closed stratum of $\Pic^n(\mathcal{C}/U)$ where $h^0(C_t, L_t)$ is constant, Riemann--Roch ensures that $h^0(C_t, \omega_{C_t} \otimes L_t^{-1})$ is also constant; by cohomology and base change, the pushforwards of $\mathcal{P}$ and $\omega_{\mathcal{C}/U} \otimes \mathcal{P}^{-1}$ are locally free on the stratum, so failure of Petri injectivity is determinantal there. The failure locus in $\Pic^n(\mathcal{C}/U)$ is therefore constructible. Moreover, it is stable under specialization: given a trait in $\Pic^n(\mathcal{C}/U)$ whose generic point lies in the failure locus, the same primitive-tensor argument from the proof of Lemma~\ref{lem:spec} (now on a smooth family, after a finite base change if necessary) shows that the special point lies in the failure locus as well. Hence the failure locus is closed in $\Pic^n(\mathcal{C}/U)$.

By properness of $\Pic^n(\mathcal{C}/U) \to U$ and the finiteness of the range $0 \le n \le 2g-2$, the union of the images of these bad loci is closed in $U$. Its open complement descends to an open substack of $\MM_g$, which is nonempty by the smooth geometric fiber constructed above and hence dense by the irreducibility of $\MM_g$ \cite{DM69}.
\end{proof}

\begin{proposition}\label{prop:rational}
For every $g \ge 2$ and every prime $\ell$ with $\ord_{\FF_\ell^\times}(2) > 2g - 2$, the nodal curve $X$ defined by \eqref{eq:common} and all of its partial normalizations satisfy the Gieseker--Petri property over $\CC$ (and in fact over any algebraically closed field of characteristic zero).
\end{proposition}

\begin{proof}
Applying Proposition~\ref{prop:partial} over $\overline{\QQ_\ell}$ with the $\ell$-adic valuation, $b_i = \ell^i$, and $\rho = 2$, we see that $X$ and all its partial normalizations satisfy the Gieseker--Petri property over $\overline{\QQ_\ell}$.

To transfer this to any algebraically closed extension of $\QQ$, fix a partial normalization $Y$ with $h$ retained nodes and a degree $0 \le n \le 2h - 2$. Line bundles of degree $n$ on $Y$ are parametrized by the $\QQ$-torus $\mathbb{G}_m^h$ of gluing scalars $(\lambda_1, \ldots, \lambda_h)$, and the dual scalars $\mu_i$ of \eqref{eq:res} are regular functions on this torus. On each constant-rank stratum of the gluing matrices cutting out $H^0(Y, A)$ and $H^0(Y, \omega_Y \otimes A^{-1})$, their kernels form vector bundles, and failure of Petri injectivity is a determinantal condition. Thus the locus of bad gluing parameters is a constructible subset of $\mathbb{G}_m^h$ defined over $\QQ$. If it were nonempty over some algebraically closed field of characteristic zero, it would contain a $\overline{\QQ}$-point and hence a $\overline{\QQ_\ell}$-point, contradicting the first paragraph.
\end{proof}

\section{The secant surface}\label{sec:surface}

For the remainder of the paper, we work over an algebraically closed field $k$ of characteristic zero. Fix $g \ge 3$, set $q \coloneqq \lfloor g/2 \rfloor$ and $d \coloneqq \lceil g/2 \rceil$, and assume that $\ord(\rho) > d$. In particular, $\rho \neq 0, \pm 1$. Let $\nu_g \colon \PP^1 \to \PP^g$ be the $g$-uple Veronese embedding with image the rational normal curve $\Gamma \coloneqq \nu_g(\PP^1) \subset \PP^g$.

\begin{lemma}\label{lem:surface}
Let $S \subset \PP^g$ be the surface swept out by the secant lines $\langle \nu_g(z), \nu_g(\rho z) \rangle$ for $z \in \PP^1 \setminus \{0, \infty\}$, together with the tangent lines to $\Gamma$ at $\nu_g(0)$ and $\nu_g(\infty)$. Then the hyperplane $H \subset \PP^g$ cutting out the divisor $a_1 + \cdots + a_g$ on $\Gamma$ intersects $S$ in the complete canonical model of $X$.
\end{lemma}

\begin{proof}
Identify $\Sym^2 \PP^1 \simeq \PP^2$ via elementary symmetric coordinates $[u_1 u_2 : u_1 v_2 + u_2 v_1 : v_1 v_2]$. Writing $z = u/v$, the unordered pairs $\{z, \rho z\}$ trace out the smooth plane conic $B \subset \PP^2$ given by
\[
  [u : v] \longmapsto [\rho u^2 : (1 + \rho) u v : v^2],
\]
whose points $[0:1]$ and $[1:0]$ correspond to the double points $2 \cdot 0$ and $2 \cdot \infty$. Restricting the standard secant resolution (the blowup of the secant variety of $\Gamma$ along $\Gamma$; cf.\ \cite{ENP20}) to $B$ yields a $\PP^1$-bundle $\widetilde{S} \to B$ mapping birationally onto $S$, and this map is an isomorphism away from $\Gamma$. By \cite[Sections~2.5--2.6, Propositions~2.5 and~2.8]{Par25}, the surface $S$ is arithmetically Cohen--Macaulay and linearly normal, with $\omega_S \simeq \OO_S$ and Hilbert polynomial $(g - 1) m^2 + 2$.

Let $H \subset \PP^g$ be the hyperplane whose restriction to $\Gamma$ is defined by $H(z) \coloneqq \prod_{i=1}^g (z - a_i)$. Note that $H$ contains no ruling of $S$: a secant ruling contained in $H$ would produce two roots of the form $z$ and $\rho z$, contradicting the distinctness of the $2g$ points $a_i, b_i$, while neither $0$ nor $\infty$ is a root of $H(z)$, so $H$ does not contain either tangent ruling. Consequently, $H$ meets every ruling transversely in a single point, so its preimage in $\widetilde{S}$ is a section $C' \simeq B \simeq \PP^1$. Downstairs, $S \cap H$ is an irreducible Cartier divisor on a Cohen--Macaulay surface that is generically reduced (in fact smooth away from $H \cap \Gamma$); hence $S \cap H$ is integral, and the induced finite birational morphism $C' \to S \cap H$ is its normalization.

Because $g \ge 3$, any length-$3$ subscheme of $\Gamma \subset \PP^g$ spans a plane. It follows that a ruling of $S$ passes through $\nu_g(a_i)$ if and only if $a_i \in \{z, \rho z\}$, which happens precisely for the two rulings indexed by $z = a_i$ and $z = a_i/\rho = b_i$ (and not for the tangent rulings at $0$ and $\infty$). Thus each of the $g$ distinct points $\nu_g(a_i)$ has exactly two branches in $S \cap H$, and hence $\delta$-invariant at least $1$. On the other hand, the Hilbert polynomial of $S \cap H$ is the first difference of that of $S$, namely $(2g - 2)m + 1 - g$, so $S \cap H$ has arithmetic genus $g$. Since $C' \simeq \PP^1$, the sum of the $\delta$-invariants of all singular points of $S \cap H$ equals $g$. Therefore each $\nu_g(a_i)$ has $\delta = 1$ and $S \cap H$ has no other singularities. At a two-branch point, the completed local ring lies inside the subring of $k[[u]] \times k[[v]]$ of pairs with equal constant term, which already has colength $1$ in the normalization; hence the two rings coincide and each $\nu_g(a_i)$ is an ordinary node.

This identifies $S \cap H$ with $X$. Finally, adjunction gives $\OO_X(1) \simeq \omega_X$, and the embedding $X \subset H \simeq \PP^{g-1}$ is linearly normal because $S$ is arithmetically Cohen--Macaulay and linearly normal.
\end{proof}

\begin{remark}\label{rem:coords}
One can read off the canonical differentials directly from this embedding. Set $F_i(z) \coloneqq H(z)/(z - a_i)$ for $1 \le i \le g$; evaluating at $a_1, \ldots, a_g$ shows that the $F_i$ form a basis of linear forms on $H$. On the ruling indexed by $z$, the point of intersection with $H$ is represented by $H(\rho z) \nu_g(z) - H(z) \nu_g(\rho z)$. Evaluating $F_i$ and dividing out the common factor $(\rho - 1) z$ gives the $i$th coordinate
\[
  \frac{F_i(z) H(\rho z) - F_i(\rho z) H(z)}{(\rho - 1) z}
  = \rho^{g-1} \prod_{j \neq i} (z - a_j)(z - b_j).
\]
Multiplying by $dz/D(z)$, where $D(z) = \prod_{j=1}^g (z - a_j)(z - b_j)$ as in \S\ref{sec:petri}, yields (up to a nonzero scalar) the unique canonical differential with simple poles at $a_i, b_i$ of opposite residues and no other poles.
\end{remark}

\section{Proof of Theorem~\ref{thm:green}}\label{sec:green}

Write $V \coloneqq H^0(X, \omega_X)$. For $q \ge 1$, the Koszul cohomology group $K_{q,1}(X, \omega_X)$ is the middle homology of the complex
\begin{equation}\label{eq:koszul}
  \bigwedge^{q+1} V \longrightarrow \bigwedge^q V \otimes V
  \xrightarrow{\ \partial\ } \bigwedge^{q-1} V \otimes H^0(X, \omega_X^2),
\end{equation}
in which the map on the left is injective.

When $g = 3$, Lemma~\ref{lem:surface} realizes $X$ as an integral plane quartic, and $K_{1,1}(X, \omega_X)$ is the kernel of $\Sym^2 V \to H^0(X, \omega_X^2)$, which vanishes because no quadric contains a plane quartic. Assume henceforth that $g \ge 4$, and set $p \coloneqq d - 2$ and $e \coloneqq q - 1$. Since $X$ is an arithmetically Cohen--Macaulay hyperplane section of $S$, it has the same graded Betti numbers as $S$. Canonical Koszul duality \cite{Gre84, AN09} identifies $K_{q,1}(X, \omega_X)^\vee$ with $K_{p,2}(X, \omega_X) \simeq K_{p,2}(S, \OO_S(1))$, as $p = g - 2 - q$.

Let $P_d \coloneqq H^0(\PP^1, \OO_{\PP^1}(d))$ and $T \coloneqq P_d^\vee$. To an element $h \wedge f \in \bigwedge^2 P_d$ we attach the alternating biform $h(z_1) f(z_2) - h(z_2) f(z_1)$. Dividing by the equation of the diagonal (affinely $z_2 - z_1$) yields a symmetric biform of bidegree $(d-1, d-1)$, hence an element of $H^0(\PP^2, \OO_{\PP^2}(d-1))$ under $\PP^2 \simeq \Sym^2 \PP^1$. This map is injective and both spaces have dimension $\binom{d+1}{2}$, so it is an isomorphism. Restricting to the conic $B$ produces the linear map
\begin{equation}\label{eq:R}
  R \colon \bigwedge^2 P_d \longrightarrow H^0(B, \OO_B(d-1)), \qquad
  h \wedge f \longmapsto \frac{h(z) f(\rho z) - h(\rho z) f(z)}{(\rho - 1) z}.
\end{equation}
From the ideal sequence of the plane conic $B \subset \PP^2$, the vanishing $H^1(\PP^2, \OO_{\PP^2}(d-3)) = 0$ implies that $R$ is surjective. Therefore $W \coloneqq \im(R^\vee) \subset \bigwedge^2 T$ has dimension $2d - 1$.

By Park's comparison \cite[\S3, diagram~(3-1) and Lemma~3.1]{Par25}, the vanishing $K_{p,2}(S, \OO_S(1)) = 0$ follows if the Koszul differential induces a surjection
\begin{equation}\label{eq:park}
  W \otimes \Sym^e T \longrightarrow
  \ker\bigl(T \otimes \Sym^{e+1} T \longrightarrow \Sym^{e+2} T\bigr).
\end{equation}
Indeed, with Park's parameters $p + 2 = d$ and $g - p - 3 = e$, the comparison map is the inclusion $W \hookrightarrow \bigwedge^2 T$ tensored with $\Sym^e T$, composed with the ordinary Koszul differential (whose image on all of $\bigwedge^2 T \otimes \Sym^e T$ is the displayed kernel). Dualizing the inclusion recovers precisely the restriction map $R$ onto the conic $B$.

The hypothesis on $\ord(\rho)$ enters through the following observation:

\begin{lemma}\label{lem:pencil}
The kernel of $R$ contains no nonzero decomposable element $h \wedge f$.
\end{lemma}

\begin{proof}
Let $h, f \in P_d$ span a two-dimensional subspace. Replacing $\{h, f\}$ by another basis rescales $h \wedge f$ by a nonzero scalar, so by eliminating a leading term if necessary we may assume $\deg h = i < j = \deg f$. If $c_1$ and $c_2$ denote the leading coefficients of $h$ and $f$, respectively, then the coefficient of $z^{i+j-1}$ in $R(h \wedge f)$ is
\[
  c_1 c_2 \, \frac{\rho^j - \rho^i}{\rho - 1}.
\]
Since $1 \le j - i \le d < \ord(\rho)$, this coefficient is nonzero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:green}]
We deduce the surjectivity of \eqref{eq:park} from Lemma~\ref{lem:pencil}, following \cite[Lemma~3.2]{Par25}. On the projective space $\PP(P_d)$ of lines in $P_d$, let $M \coloneqq \ker(T \otimes \OO \to \OO(1))$. Contraction induces a morphism of vector bundles $\phi \colon W \otimes \OO \to M(1)$. At a point $[h] \in \PP(P_d)$ corresponding to a line $kh \subset P_d$, the dual of the fiber map $\phi_{[h]}$ is identified under $W^\vee \simeq H^0(B, \OO_B(d-1))$ with
\[
  (P_d / kh) \otimes kh \longrightarrow W^\vee, \qquad
  (f \bmod kh) \otimes h \longmapsto R(h \wedge f),
\]
up to sign. By Lemma~\ref{lem:pencil}, this dual map is injective at every point of $\PP(P_d)$, so $\phi$ is surjective. Its kernel $E \coloneqq \ker \phi$ is therefore a vector bundle of rank $(2d - 1) - d = d - 1$. Since $\det M \simeq \OO(-1)$, we have $\det M(1) \simeq \OO(d - 1)$ and hence $\det E \simeq \OO(1 - d)$.

Consider the two dual short exact sequences
\begin{align*}
  0 &\longrightarrow \OO(-2) \longrightarrow P_d \otimes \OO(-1) \longrightarrow M^\vee(-1) \longrightarrow 0, \\
  0 &\longrightarrow M^\vee(-1) \longrightarrow W^\vee \otimes \OO \longrightarrow E^\vee \longrightarrow 0.
\end{align*}
Twisting the first sequence by $1 - i$ shows that $H^i\bigl((M^\vee(-1))(1 - i)\bigr) = 0$ for all $i \ge 1$, because $H^i(\OO(-i)) = H^{i+1}(\OO(-1 - i)) = 0$ on $\PP^d$. Hence $M^\vee(-1)$ is $1$-regular in the sense of Castelnuovo--Mumford, and the second sequence then implies that $E^\vee$ is $0$-regular. By \cite[Proposition~1.8.9]{Laz04}, tensor powers of a $0$-regular vector bundle on projective space are $0$-regular. Since $\charac k = 0$, the exterior power $\bigwedge^{d-2} E^\vee$ is a direct summand of $(E^\vee)^{\otimes (d-2)}$ (and is simply $\OO$ when $d = 2$), so it is $0$-regular as well. From the isomorphism
\[
  E \simeq \Bigl(\bigwedge^{d-2} E^\vee\Bigr)(1 - d),
\]
we conclude that $E$ is $(d - 1)$-regular, and in particular $H^1(E(e)) = 0$ for every $e \ge d - 2$. Our index $e = q - 1$ satisfies $e = d - 2$ when $g$ is odd and $e = d - 1$ when $g$ is even. Taking global sections of
\[
  0 \longrightarrow E(e) \longrightarrow W \otimes \OO(e) \longrightarrow M(e + 1) \longrightarrow 0
\]
therefore yields the surjectivity of \eqref{eq:park}, proving $K_{q,1}(X, \omega_X) = 0$.

Finally, choose a one-parameter smoothing of $X$ as in \S\ref{sec:smooth}. On both the special and smooth fibers, $h^0(\omega) = g$ and $h^1(\omega^2) = h^0(\omega^{-1}) = 0$, whence $h^0(\omega^2) = 3g - 3$. By cohomology and base change, \eqref{eq:koszul} extends to a complex of vector bundles of constant ranks commuting with restriction to the fibers. Upper semicontinuity of the middle homology dimension implies that $K_{q,1} = 0$ on the smooth generic fiber, and hence on a dense open substack of $\MM_g$ by irreducibility \cite{DM69}.
\end{proof}


\begin{thebibliography}{AFPRW19}

\bibitem[AF11]{AF11}
Marian Aprodu and Gavril Farkas.
\newblock \href{https://doi.org/10.1112/S0010437X10005099}{Green's conjecture for curves on arbitrary K3 surfaces}.
\newblock \emph{Compos. Math.}, 147(3):839--851, 2011.

\bibitem[AFPRW19]{AFPRW19}
Marian Aprodu, Gavril Farkas, \c{S}tefan Papadima, Claudiu Raicu, and Jerzy Weyman.
\newblock \href{https://arxiv.org/abs/1810.11635}{Koszul modules and Green's conjecture}.
\newblock \emph{Invent. Math.}, 218(3):657--720, 2019.

\bibitem[AN09]{AN09}
Marian Aprodu and Jan Nagel.
\newblock \href{https://doi.org/10.1090/ulect/052}{\emph{Koszul Cohomology and Algebraic Geometry}}, volume~52 of \emph{University Lecture Series}.
\newblock American Mathematical Society, Providence, RI, 2009.

\bibitem[Bak08]{Bak08}
Matthew Baker.
\newblock \href{https://doi.org/10.2140/ant.2008.2.613}{Specialization of linear systems from curves to graphs}.
\newblock \emph{Algebra Number Theory}, 2(6):613--653, 2008.

\bibitem[CT08]{CT08}
Abel Castorena and Montserrat Teixidor i Bigas.
\newblock \href{https://doi.org/10.1016/j.jpaa.2007.10.021}{Divisorial components of the Petri locus for pencils}.
\newblock \emph{J. Pure Appl. Algebra}, 212(6):1500--1508, 2008.

\bibitem[COP19]{COP19}
Melody Chan, Brian Osserman, and Nathan Pflueger.
\newblock \href{https://doi.org/10.1112/blms.12273}{The Gieseker--Petri theorem and imposed ramification}.
\newblock \emph{Bull. Lond. Math. Soc.}, 51(6):945--960, 2019.

\bibitem[CDPR12]{CDPR12}
Filip Cools, Jan Draisma, Sam Payne, and Elina Robeva.
\newblock \href{https://doi.org/10.1016/j.aim.2012.02.019}{A tropical proof of the Brill--Noether theorem}.
\newblock \emph{Adv. Math.}, 230(2):759--776, 2012.

\bibitem[DM69]{DM69}
Pierre Deligne and David Mumford.
\newblock \href{https://doi.org/10.1007/BF02684599}{The irreducibility of the space of curves of given genus}.
\newblock \emph{Inst. Hautes \'Etudes Sci. Publ. Math.}, (36):75--109, 1969.

\bibitem[ENP20]{ENP20}
Lawrence Ein, Wenbo Niu, and Jinhyung Park.
\newblock \href{https://doi.org/10.1007/s00222-020-00976-5}{Singularities and syzygies of secant varieties of nonsingular projective curves}.
\newblock \emph{Invent. Math.}, 222(2):615--665, 2020.

\bibitem[EH83]{EH83}
David Eisenbud and Joe Harris.
\newblock A simpler proof of the Gieseker--Petri theorem on special divisors.
\newblock \emph{Invent. Math.}, 74(2):269--280, 1983.

\bibitem[Gie82]{Gie82}
David Gieseker.
\newblock \href{https://doi.org/10.1007/BF01389394}{Stable curves and special divisors: Petri's conjecture}.
\newblock \emph{Invent. Math.}, 66(2):251--275, 1982.

\bibitem[Gre84]{Gre84}
Mark~L. Green.
\newblock \href{https://doi.org/10.4310/jdg/1214438426}{Koszul cohomology and the geometry of projective varieties}.
\newblock \emph{J. Differential Geom.}, 19(1):125--171, 1984.

\bibitem[GH80]{GH80}
Phillip Griffiths and Joseph Harris.
\newblock \href{https://doi.org/10.1215/S0012-7094-80-04717-1}{On the variety of special linear systems on a general algebraic curve}.
\newblock \emph{Duke Math. J.}, 47(1):233--272, 1980.

\bibitem[JP14]{JP14}
David Jensen and Sam Payne.
\newblock \href{https://doi.org/10.2140/ant.2014.8.2043}{Tropical independence I: Shapes of divisors and a proof of the Gieseker--Petri theorem}.
\newblock \emph{Algebra Number Theory}, 8(9):2043--2066, 2014.

\bibitem[Kem21]{Kem21}
Michael Kemeny.
\newblock \href{https://doi.org/10.1007/s00222-020-01001-5}{Universal secant bundles and syzygies of canonical curves}.
\newblock \emph{Invent. Math.}, 223(3):995--1026, 2021.

\bibitem[Laz86]{Laz86}
Robert Lazarsfeld.
\newblock Brill--Noether--Petri without degenerations.
\newblock \emph{J. Differential Geom.}, 23(3):299--307, 1986.

\bibitem[Laz04]{Laz04}
Robert Lazarsfeld.
\newblock \emph{Positivity in Algebraic Geometry. I}, volume~48 of \emph{Ergebnisse der Mathematik und ihrer Grenzgebiete}.
\newblock Springer-Verlag, Berlin, 2004.

\bibitem[Oss06]{Oss06}
Brian Osserman.
\newblock \href{https://doi.org/10.5802/aif.2209}{A limit linear series moduli scheme}.
\newblock \emph{Ann. Inst. Fourier (Grenoble)}, 56(4):1165--1205, 2006.

\bibitem[Par25]{Par25}
Jinhyung Park.
\newblock \href{https://doi.org/10.2140/ant.2025.19.1029}{Syzygies of tangent-developable surfaces and K3 carpets via secant varieties}.
\newblock \emph{Algebra Number Theory}, 19(6):1029--1048, 2025.

\bibitem[RS22]{RS22}
Claudiu Raicu and Steven~V. Sam.
\newblock \href{https://doi.org/10.1112/S0010437X21007703}{Bi-graded Koszul modules, K3 carpets, and Green's conjecture}.
\newblock \emph{Compos. Math.}, 158(1):33--56, 2022.

\bibitem[Voi02]{Voi02}
Claire Voisin.
\newblock Green's generic syzygy conjecture for curves of even genus lying on a K3 surface.
\newblock \emph{J. Eur. Math. Soc. (JEMS)}, 4(4):363--404, 2002.

\bibitem[Voi05]{Voi05}
Claire Voisin.
\newblock \href{https://doi.org/10.1112/S0010437X05001387}{Green's canonical syzygy conjecture for generic curves of odd genus}.
\newblock \emph{Compos. Math.}, 141(5):1163--1190, 2005.

\bibitem[Wel85]{Wel85}
Gerald~E. Welters.
\newblock \href{https://doi.org/10.24033/asens.1500}{A theorem of Gieseker--Petri type for Prym varieties}.
\newblock \emph{Ann. Sci. \'Ecole Norm. Sup. (4)}, 18(4):671--683, 1985.

\end{thebibliography}
\end{document}